\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P19},pdfsubject={DOI: 10.5281/zenodo.23355731},pdfkeywords={CF Dependence, P19, 10.5281/zenodo.23355731}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Law}{\operatorname{Law}}
\newcommand{\ii}{\mathrm i}

\newcommand{\Dt}{D_{\mathrm{tot}}}
\title[Prescribed-marginal dependence synthesis]{Prescribed-marginal dependence synthesis with moment and Fourier constraints}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355731}{10.5281/zenodo.23355731}.}
\date{13 October 2026}
\subjclass[2020]{60E10, 60E15, 62H20, 42A38}
\keywords{Prescribed marginals, dependence synthesis, characteristic function,
finite moment constraints, signed tensor perturbation, Fourier interpolation}
\begin{document}
\begin{abstract}
We construct joint laws with prescribed marginals while imposing finite
moment constraints, spectral zeros and several Fourier targets simultaneously.
One centered-tensor lemma gives both a rational lattice construction and a
local complex interpolation theorem for fixed marginal densities bounded
below on intervals. The lattice parameters have an exact positivity body;
a weighted absolute-value bound describes only a guaranteed inner region.
A convolution family attains every pure Fourier defect between zero and
one while concealing dependence from any preassigned finite moment depth
and preserving two algebraic contacts. Its sharp radius extends to arbitrary real signed measures with the
same finite support and prescribed zero multiplicities.
A three-sign model provides a complementary global calibration: we determine
the exact dominant regime for unequal pair correlations and the full
profile for equal pair correlations. At the transition, strictly positive
laws can have quartic contact along a distinguished direction, while
the contact is quadratic in transverse directions.
The constructions use the classical centered-product mechanism; the point
is the simultaneous realization and the precise scope of its constraints.
For unequal three-sign laws, the largest pair coefficient is the global Fourier defect exactly when $2q^2\ge R_2+\tau^2$, leaving a sharply delimited interior regime.
\end{abstract}
\maketitle

\section{The synthesis problem and its three levels of feasibility}
\label{sec:intro}
Let $F_1,\ldots,F_d$ be fixed probability laws on $\R$, with $d\ge2$, and
write $Q=\bigotimes_{i=1}^dF_i$. For a coupling $P$ of these marginals set
\begin{equation}\label{eq:defect}
 \Delta_P(t)=\int e^{\ii\langle t,x\rangle}\,d(P-Q)(x),\qquad
 \Dt(P)=\sup_{t\in\R^d}|\Delta_P(t)|.
\end{equation}
Our targets are values of $\Delta_P$, not of $\varphi_P$ itself. A target
for $\varphi_P$ is converted by subtracting the known $\varphi_Q$.
Several assigned values need not determine the supremum in
\eqref{eq:defect}; a global maximization argument is a separate matter.

We ask for more than fixed one-dimensional marginals. Call a coupling
\emph{pure} when every proper coordinate subfamily has exactly its product
law. All tensor constructions below have this property. By
\cite[Theorem~2.1 and Corollary~2.2]{P15}, normalized partition interaction
measures then coincide with $P-Q$, and $\Dt(P)\le1$. We use those results
by citation, rather than repeating the covariance proof of the ceiling.
The three-sign laws in Section~\ref{sec:three} need not be pure and are
not subject to that restricted ceiling.

The starting mechanism is classical: perturb an independent law by products
of centered one-dimensional functions. Sarmanov-type distributions and
copulas use precisely this preservation of marginals
\cite{Sarmanov1966,JohnsonKotz1975,Wang1990}, as do Lancaster's interaction expansions~\cite{Lancaster1969}; see the multivariate
Bernoulli-mixture representation in \cite[Section~3.1, Theorem~3]{BlierWong}
and the discrete kernel constructions in \cite[Sections~2.2--2.4]{Michels}.
We do not claim the centered-product principle as a new general method.
Instead, we choose its factors to satisfy moment annihilation and Fourier
interpolation at once. On a lattice, algebraic contact ideals from
\cite[Theorem~6.1]{P18} provide the factors. For densities, differential
operators applied to compactly supported smooth functions play the same role.

Three feasibility statements must not be conflated. A norm inequality gives
a guaranteed inner region of parameters. Pointwise nonnegativity gives the
exact region for a selected family. Neither generally characterizes every
coupling with the prescribed marginals. In our finite example the norm
region is strictly smaller than the family region. In the three-sign
calibration, by contrast, Fourier--Walsh inversion parametrizes every law
with the specified moments, so positivity there is genuinely complete.

The main constructions are given in Theorems~\ref{thm:lattice},
\ref{thm:convolution} and~\ref{thm:smooth}. The first interpolates finitely
many real targets on a fixed grid. The second reaches the pure ceiling
while retaining an arbitrarily large \emph{preassigned finite} moment
mask. The third gives an explicit affine right inverse for finitely many
complex Fourier evaluations at fixed continuous marginals. Theorems in
Section~\ref{sec:three} then show how global compatibility and the maximizing
frequency can behave outside the pure stratum.

We use $\widehat\sigma(t)=\int e^{\ii tx}\,d\sigma(x)$ for a finite signed
measure. Statements about moments concern finite absolute moments, never
identities between divergent integrals. A frequency zero of order at least
$e$ means vanishing derivatives of orders $0,\ldots,e-1$ in that coordinate;
its order along a diagonal can be larger.

\section{One centered-tensor lemma}
\label{sec:tensor}
The purpose of the next lemma is to settle preservation and positivity once.
Subsequent proofs only construct suitable one-dimensional signed measures.

\begin{lemma}[Marginal preservation and exact family positivity]
\label{lem:tensor}
For $1\le i\le d$ and $1\le\ell\le m$, let $\sigma_{i\ell}$ be finite real
signed measures such that $\sigma_{i\ell}(\R)=0$ and
$u_{i\ell}=d\sigma_{i\ell}/dF_i\in L^\infty(F_i)$. For $v\in\R^m$ put
\begin{align}
 P_v&=Q+\sum_{\ell=1}^m v_\ell\bigotimes_{i=1}^d\sigma_{i\ell},
                                                   \label{eq:tensorlaw}\\
 h_v(x)&=1+\sum_{\ell=1}^m v_\ell\prod_{i=1}^d u_{i\ell}(x_i).
                                                   \label{eq:tensordensity}
\end{align}
Then $P_v$ is a probability law if and only if $h_v\ge0$ $Q$-almost
everywhere. Whenever it is a probability, it is pure with marginals $F_i$,
and
\begin{equation}\label{eq:tensorfourier}
 \Delta_{P_v}(t)=\sum_{\ell=1}^m v_\ell
                  \prod_{i=1}^d\widehat\sigma_{i\ell}(t_i).
\end{equation}
If each summand annihilates at least one factor of an absolutely integrable
product observable, its expectation under $P_v$ equals that under $Q$.
In particular, moment annihilation in one coordinate suffices for the
corresponding mixed moment. A sufficient positivity condition is
\begin{equation}\label{eq:innerbody}
 \sum_\ell |v_\ell|\prod_i\|u_{i\ell}\|_\infty\le1.
\end{equation}
Strict inequality gives $h_v$ bounded below by a positive constant.
\end{lemma}
\begin{proof}
The density of the signed measure \eqref{eq:tensorlaw} with respect to $Q$
is \eqref{eq:tensordensity}. Its total mass is one, since each tensor
summand has mass zero. Thus nonnegativity is necessary and sufficient.
For every proper set of coordinates, integrate over any missing coordinate;
the corresponding factor of every signed summand has integral zero.
This proves the full product law on that proper set, not merely its
one-dimensional marginals. Fubini for finite signed tensor measures gives
\eqref{eq:tensorfourier}. The same calculation applies to the asserted
product observables. Bounded density ratios ensure their absolute
integrability whenever it holds under $Q$. Finally,
$|h_v-1|\le\sum_\ell|v_\ell|\prod_i\|u_{i\ell}\|_\infty$ almost everywhere.
\end{proof}

All constructions below have finitely many factors; no convergence of an
infinite interaction expansion is required. If an assigned target is
nonzero, \eqref{eq:defect} gives a lower bound on $\Dt$, but not an equality.
The parameter-to-target map will be an explicit identity. No inverse
function theorem is needed to establish its local rank.

\section{Cardinal synthesis on a prescribed lattice}
\label{sec:lattice}
A symmetric signed measure on $\{-N,\ldots,N\}$ has Fourier transform
$D(\cos t)$, where
\begin{equation}\label{eq:radial}
 D(u)=\sum_{j=0}^N a_jT_j(u),\qquad
 \sigma\{0\}=a_0,\quad\sigma\{j\}=\sigma\{-j\}=a_j/2\ (j>0).
\end{equation}
Here $T_j(\cos t)=\cos jt$. The coefficient $a_j$ for $j>0$ is a combined
radial mass, not the mass at either individual site.

Let $\alpha_j\in(-1,1)$ be algebraic contact points. Group conjugate points
by their distinct minimal polynomials $M_j\in\Q[u]$; within a conjugacy
class take the largest required multiplicity $e_j$. For $k\ge1$ set
\begin{equation}\label{eq:contactB}
 B(u)=(1-u)^k\prod_j M_j(u)^{e_j}.
\end{equation}
By \cite[Theorem~6.1]{P18}, divisibility by $B$ is exactly the rational
one-dimensional contact and low-even-moment condition. Its degree is the
corresponding least radius. We invoke that theorem; the new task here is
to lift several cardinal components to a joint probability with fixed
marginals.

\begin{theorem}[Independent lattice Fourier targets]
\label{thm:lattice}
Let $m\ge1$ and choose distinct $\beta_1,\ldots,\beta_m\in\Q\cap(-1,1)$ with
$B(\beta_\ell)\ne0$, and put $N=\deg B+m-1$ and
\begin{equation}\label{eq:cardinal}
 D_\ell(u)=\frac{B(u)}{B(\beta_\ell)}
       \prod_{j\ne\ell}\frac{u-\beta_j}{\beta_\ell-\beta_j}.
\end{equation}
Let $\sigma_\ell$ be its measure from \eqref{eq:radial}. Fix any
probability laws $F_i$ supported on $\{-N,\ldots,N\}$ and strictly positive
at every site. Put $u_{i\ell}(x)=\sigma_\ell\{x\}/F_i\{x\}$.
The law
\begin{equation}\label{eq:latticelaw}
 P_v=\bigotimes_iF_i+\sum_\ell v_\ell\sigma_\ell^{\otimes d}
\end{equation}
is nonnegative exactly for
\begin{equation}\label{eq:latticebody}
 \mathcal V=\left\{v:\ 1+\sum_\ell v_\ell\prod_i u_{i\ell}(x_i)\ge0
                     \text{ for every }x\in\{-N,\ldots,N\}^d\right\}.
\end{equation}
This is a compact convex set with nonempty interior, contained in
$[-1,1]^m$ and containing the region \eqref{eq:innerbody}.
Every $v\in\mathcal V$ gives a pure coupling and, with
$t_\ell=\arccos\beta_\ell$,
\begin{equation}\label{eq:cardinaltarget}
 \Delta_{P_v}(t_\ell,\ldots,t_\ell)=v_\ell.
\end{equation}
Every mixed moment with at least one exponent below $2k$ equals its
independent value. For every root $\alpha$ of a prescribed $M_j$ in
$(-1,1)$, the defect has a coordinate zero of order at least $e_j$ at
$t_i=\pm\arccos\alpha$ modulo $2\pi$, for arbitrary other frequencies.
On the common diagonal the order is at least $de_j$.
Rational $F_i$ and $v$ give rational probabilities.
\end{theorem}
\begin{proof}
The polynomials in \eqref{eq:cardinal} have rational Chebyshev coefficients,
are divisible by $B$, and satisfy $D_\ell(\beta_j)=\delta_{\ell j}$.
The cited contact theorem gives $\sigma_\ell(\R)=0$ and the even moment
annihilations through order $2k-2$; odd moments vanish by symmetry.
Apply Lemma~\ref{lem:tensor}. All grid atoms of $Q$ are positive, so its
almost-everywhere criterion is exactly \eqref{eq:latticebody}, and
\begin{equation}\label{eq:latticefourier}
 \Delta_{P_v}(t)=\sum_\ell v_\ell\prod_i D_\ell(\cos t_i).
\end{equation}
This proves \eqref{eq:cardinaltarget} and moment preservation.
At an interior contact $\sin(\arccos\alpha)\ne0$, so composition with
cosine preserves the polynomial multiplicity. In each summand on the
diagonal the $d$ factors multiply, proving the stated lower order there.
All these are lower multiplicity bounds; further cancellation can occur.
The set \eqref{eq:latticebody} is closed and convex. The weights in
\eqref{eq:innerbody} are finite and positive: each $D_\ell$ is nonzero,
and the grid masses are positive. Hence it contains a full neighborhood
of zero. The pure-stratum ceiling \cite[Corollary~2.2]{P15}, applied to
\eqref{eq:cardinaltarget}, gives $|v_\ell|\le1$. Thus $\mathcal V$ is bounded
and compact. The finite mass formula proves the rationality assertion.
\end{proof}

This theorem characterizes the selected $m$-dimensional family, not all
couplings of the $F_i$. The radius $N$ is that of a one-dimensional
cardinal construction; no universal lower bound for arbitrary
multivariate designs is inferred. Rational target points avoid another
obstruction: with rational coefficients, values at conjugate algebraic
points cannot in general be assigned independently.

The sufficient norm region need not be exact. Let both marginals be
uniform on $\{-2,-1,0,1,2\}$, take $B=1-u$, $\beta_1=0$, $\beta_2=1/2$.
Then
\[
 D_1=2T_0-3T_1+T_2,\qquad D_2=-2T_0+4T_1-2T_2.
\]
For radial positions $0,1,2$ the density ratios $(u_1,u_2)$ are respectively
\[
 (10,-10),\qquad(-15/2,10),\qquad(5/2,-5).
\]
At $v=(1/100,-1/100)$ the joint density ratio, in these radial positions,
is the explicit matrix
\begin{equation}\label{eq:strictbodyexample}
 \frac1{16}\begin{pmatrix}16&20&12\\20&9&21\\12&21&13\end{pmatrix}.
\end{equation}
It is strictly positive, whereas
$\sum_\ell|v_\ell|\|u_\ell\|_\infty^2=2>1$.
The example distinguishes an inner bound from exact family feasibility;
it does not suggest checking a large grid in place of the theorem.

\section{Saturation with finite moment masking and algebraic contacts}
\label{sec:saturation}
Local interpolation permits independent small targets. To reach the pure
ceiling, we instead choose a balanced parity component whose absolute
value is one at every atom. Its coefficients must remain nonnegative
before the sign is applied. The following polynomial provides that
compatibility explicitly.

\begin{proposition}[A critical-polynomial parity component]
\label{prop:carrier}
Let
\begin{equation}\label{eq:M}
 M(u)=31u^2-2u-9,\qquad h(u)=\frac{(1-u)^2M(u)}{96}.
\end{equation}
There is a symmetric probability law $F$ with strictly positive radial
masses on $0,1,2,3,4$ given by
\begin{equation}\label{eq:radialF}
 (f_0,f_1,f_2,f_3,f_4)=\frac1{768}(125,256,228,128,31),
\end{equation}
for which
\begin{equation}\label{eq:parityh}
 \E_F[(-1)^X e^{\ii tX}]=h(\cos t),\quad
 h(1)=0,\quad h(-1)=1.
\end{equation}
Its second and fourth ordinary moments are $11/3$ and $347/12$, and
$\E_F[(-1)^XX^4]=5/4$.
For each $d\ge2$ and $|\lambda|\le1$,
\begin{equation}\label{eq:baseparity}
 P_\lambda(x)=F^{\otimes d}(x)
       \left(1+\lambda\prod_i(-1)^{x_i}\right)
\end{equation}
is pure, has $\Dt(P_\lambda)=|\lambda|$, and satisfies
\begin{equation}\label{eq:fourthcompatibility}
 \E_{P_\lambda}\prod_i X_i^4
       =(347/12)^d+\lambda(5/4)^d.
\end{equation}
Its product moments with at least one exponent below four agree with
independence. Its coordinate Fourier zeros include the two interior roots
of $M(\cos t)$.
\end{proposition}
\begin{proof}
The Chebyshev expansion is the polynomial identity
\begin{equation}\label{eq:hexpansion}
 h(u)=\frac{125T_0-256T_1+228T_2-128T_3+31T_4}{768}.
\end{equation}
Taking absolute values of these alternating coefficients gives
\eqref{eq:radialF}; their sum is $h(-1)=1$. Formula \eqref{eq:parityh}
follows from \eqref{eq:radial}, and $h(1)=0$ says that both parities have
mass $1/2$. The moment sums from \eqref{eq:radialF} give the three stated
values. Equivalently, $h(\cos t)$ starts with $(5/96)t^4$, which gives the
signed fourth moment $4!\,(5/96)=5/4$.
Apply Lemma~\ref{lem:tensor} to $\sigma\{x\}=(-1)^xF\{x\}$.
Both product parities have positive mass, so $|\lambda|\le1$ is necessary
as well as sufficient in \eqref{eq:baseparity}. Its Fourier defect is
$\lambda\prod_i h(\cos t_i)$. Since $|h(\cos t)|\le1$ as an expectation
of a unit-modulus variable, and $h(-1)=1$, its supremum is $|\lambda|$,
attained at $t_i=\pi$. Moment and contact assertions follow from the
factors of $h$; the mixed fourth moment follows by factorization.
\end{proof}

The arithmetic source of $M$ is transparent. In the normalization of
\cite[Proposition~2.1]{P03}, $A_6(x)=5-20x+6x^2$, and direct substitution gives
\begin{equation}\label{eq:A6bridge}
 (1+u)^2A_6\left(\frac{1-u}{1+u}\right)=M(u).
\end{equation}
If $x=\tan^2\theta$, the substitution is $u=\cos(2\theta)$.
Thus these contacts occur at doubled angles; they are not silently
identified with the original critical angles. The roots
$\alpha_\pm=(1\pm2\sqrt{70})/31$ lie in $(-1,1)$ and are conjugate,
since the discriminant of $M$ is $1120$, a nonsquare.
No general irreducibility result is needed for the substitution itself.

\begin{theorem}[Saturation at any preassigned finite depth]
\label{thm:convolution}
Let $k,e\ge0$ be integers, $k+e\ge1$. Take independent fair signs
$\varepsilon_1,\ldots,\varepsilon_{2k}$ and independent $Z_j\sim F$ from
Proposition~\ref{prop:carrier}, and define
\[
 Y=\frac12\sum_{j=1}^{2k}\varepsilon_j+\sum_{j=1}^e Z_j,
 \qquad G_{k,e}=\Law(Y),\qquad N=k+4e.
\]
This is a rational symmetric law with positive mass at every integer
site in $[-N,N]$. Its parity transform is
\begin{equation}\label{eq:convolutiontransform}
 g_{k,e}(t)=\E[(-1)^Ye^{\ii tY}]
 =\left(\frac{1-\cos t}{2}\right)^k
  \left(\frac{(1-\cos t)^2M(\cos t)}{96}\right)^e.
\end{equation}
For fixed $k,e,d$, the family
\begin{equation}\label{eq:convolutionlaw}
 P_\lambda=G_{k,e}^{\otimes d}
               \left(1+\lambda\prod_i(-1)^{x_i}\right)
\end{equation}
is a probability exactly for $|\lambda|\le1$, is pure, and has
$\Dt(P_\lambda)=|\lambda|$. Its mixed moments with at least one exponent
below $2k+4e$ equal the independent moments. If $e\ge1$, each coordinate
has the contacts $\cos t_i=\alpha_\pm$ with order at least $e$.
The radius $N=k+4e$ is smallest for any \emph{nonzero real
one-dimensional signed measure} supported on an integer interval
$[-N,N]$ with these moment and contact conditions.
\end{theorem}
\begin{proof}
The half-sum of $2k$ signs has rational positive masses at all integers
from $-k$ to $k$ and characteristic function $\cos^{2k}(t/2)$.
Convolution with $e$ full-support copies of $F$ proves the support and
rationality assertions. Parity transforms multiply under convolution;
$\cos^{2k}((t+\pi)/2)=((1-\cos t)/2)^k$ and \eqref{eq:parityh} give
\eqref{eq:convolutiontransform}. In particular $g_{k,e}(0)=0$,
$g_{k,e}(\pi)=1$, and $|g_{k,e}(t)|\le1$.
The same tensor argument as for \eqref{eq:baseparity} proves the exact
parameter range, purity and supremum. Near zero the factor at $u=1$
has multiplicity $k+2e$, so all signed moments below $2k+4e$ vanish.
The conjugate factors $M^e$ give the contacts. For the stronger radius assertion, take any nonzero real signed measure
$\sigma$ supported on the integer interval $[-N,N]$ with the stated moment
annihilation and contacts. Its Fourier transform is a Laurent polynomial
$\phi(z)=\sum_{j=-N}^Nc_jz^j$ for $z=e^{it}$, and
$z^N\phi(z)$ is a nonzero ordinary polynomial of degree at most $2N$.
Moment annihilation below $2k+4e$ forces a zero of multiplicity at least
$2k+4e$ at $z=1$. For $e\ge1$, the two distinct real roots of $M(u)$
in $(-1,1)$ give four distinct points $z=e^{\pm i\arccos\alpha_\pm}$,
each with multiplicity at least $e$; these points differ from $1$.
Counting roots with multiplicity yields $2N\ge2k+8e$, hence
$N\ge k+4e$. The case $e=0$ follows from the multiplicity at $1$
alone. Our component attains this lower bound. No rationality or symmetry
is used in the lower-bound argument.
\end{proof}

For $|\lambda|<1$ all masses in \eqref{eq:convolutionlaw} are positive;
at $|\lambda|=1$ one product-parity class vanishes. The value one agrees
with the sharp pure-stratum ceiling of \cite[Corollary~2.2]{P15}.
The quantifiers are important: choose the finite depth $k,e$ first and
then fix $G_{k,e}$ while varying $\lambda$. Increasing depth changes the
marginal in advance. The theorem neither conceals all orders for one
fixed compact marginal nor proves a minimal support radius among every
possible multivariate coupling design; its radius statement concerns the
one-dimensional signed Fourier factor with exactly the specified contact
and moment conditions. The spectral coordinates, the
moments and $\lambda$ are linked, as \eqref{eq:fourthcompatibility} shows;
they cannot all be prescribed independently.

\section{Local complex control without changing the continuous marginals}
\label{sec:smooth}
On a lattice, a polynomial in $\cos t$ prescribes contacts. On the line,
a polynomial in $t^2$ can instead be implemented by a differential
operator. Compact support makes integration by parts exact and allows
us to work only where the given marginals already have a positive lower
bound.

\begin{theorem}[An affine right inverse for complex Fourier targets]
\label{thm:smooth}
Suppose $F_i$ have densities $f_i\ge\eta_i>0$ almost everywhere on
$[-a_i,a_i]$, with $a_i>0$. Let $k\ge1$, let $\xi_1,\ldots,\xi_s>0$ be
distinct required zero frequencies with orders $e_j\ge1$, and let
$\tau_1,\ldots,\tau_m>0$, $m\ge1$, be distinct target frequencies disjoint from
the zeros. There are real compactly supported smooth functions
$s_{i\ell}$ and $s^{\mathrm I}_{1\ell}$, supported within the given
intervals, for which
\begin{equation}\label{eq:complexdensity}
 p_z=\prod_i f_i+
    \sum_{\ell=1}^m\Re z_\ell\prod_i s_{i\ell}
   +\sum_{\ell=1}^m\Im z_\ell\,s^{\mathrm I}_{1\ell}
                                      \prod_{i=2}^d s_{i\ell}
\end{equation}
has the following properties for all $z$ in an explicit full-dimensional
neighborhood of zero in $\mathbb C^m$.
It is a probability density with exactly the prescribed marginals and
all proper product marginals, and
\begin{equation}\label{eq:complexvalues}
 \Delta_{P_z}(\tau_\ell,\ldots,\tau_\ell)=z_\ell.
\end{equation}
Every existing product moment with at least one exponent below $2k$
is unchanged. In every coordinate the defect has zeros of order at least
$2k$ at zero and at least $e_j$ at each $\pm\xi_j$.
The perturbation $p_z-\prod_i f_i$ is smooth and compactly supported;
the full density is smooth if the original $f_i$ are smooth.
\end{theorem}
\begin{proof}
Put
\begin{align}
 B_*(v)&=v^k\prod_{j=1}^s(v-\xi_j^2)^{e_j},\nonumber\\
 L_\ell(v)&=\frac{B_*(v)}{B_*(\tau_\ell^2)}
        \prod_{r\ne\ell}\frac{v-\tau_r^2}{\tau_\ell^2-\tau_r^2}.
                                                   \label{eq:smoothcardinal}
\end{align}
Choose $0<\delta_i<\min\{a_i,\pi/(2\max_\ell\tau_\ell)\}$ and an even
nonnegative $C^\infty$ density $g_i$ supported on $[-\delta_i,\delta_i]$.
Then $\widehat g_i(\tau_\ell)\ge\cos(\delta_i\tau_\ell)>0$.
Define
\begin{equation}\label{eq:differential}
 s_{i\ell}=\frac{L_\ell(-\partial_x^2)g_i}{\widehat g_i(\tau_\ell)},
 \qquad s^{\mathrm I}_{1\ell}=-s'_{1\ell}/\tau_\ell.
\end{equation}
Differentiation preserves the compact supports. Under our Fourier
convention $\widehat{s'}(t)=-\ii t\widehat s(t)$, so
\begin{align}
 \widehat s_{i\ell}(t)
  &=\frac{L_\ell(t^2)\widehat g_i(t)}{\widehat g_i(\tau_\ell)},\nonumber\\
 \widehat s_{i\ell}(\tau_r)&=\delta_{\ell r},\qquad
 \widehat s^{\mathrm I}_{1\ell}(\tau_r)=\ii\delta_{\ell r}.
                                                   \label{eq:smoothfourier}
\end{align}
Each $s_{i\ell}$ is a linear combination of derivatives of order at least
$2k$. Integration by parts therefore annihilates its moments below $2k$;
the extra derivative in the imaginary channel also has that property.
Every component has zero mass and the asserted contact factors.

The ratios $s_{i\ell}/f_i$, set to zero off their supports, have finite
essential suprema $M_{i\ell}$. Put
$M^{\mathrm I}_{1\ell}=\|s^{\mathrm I}_{1\ell}/f_1\|_\infty$.
An explicit sufficient region is
\begin{equation}\label{eq:complexbudget}
 \sum_\ell\left(
 |\Re z_\ell|\prod_iM_{i\ell}
 +|\Im z_\ell|M^{\mathrm I}_{1\ell}\prod_{i=2}^dM_{i\ell}
 \right)\le1.
\end{equation}
Every coefficient here is finite and positive by
\eqref{eq:smoothfourier}. This weighted absolute-value ball has nonempty
interior in $\R^{2m}$. Apply Lemma~\ref{lem:tensor} with the $2m$ real
channels. It proves positivity, proper marginal preservation and the
moment assertions. Evaluating \eqref{eq:smoothfourier} gives
\eqref{eq:complexvalues} exactly. Zeros at $\pm\xi_j$ retain multiplicity
because these frequencies are nonzero; the zero at the origin has order
at least $2k$. This proves the theorem.
\end{proof}

Thus local surjectivity is supplied by a displayed affine right inverse,
not by solving a nonlinear system. Locality comes only from positivity.
The exact region for the chosen channels is again the almost-everywhere
nonnegativity condition of Lemma~\ref{lem:tensor}; \eqref{eq:complexbudget}
need not be its full boundary. Its size depends on the original marginals,
the prescribed frequencies, the moment depth and the contact orders.
There is no uniform radius over all such inputs.

No global moment hypothesis was needed to construct the law. Statements
of moment preservation concern the moments that exist. The marginal
laws themselves were not smoothed or replaced; if they are only measurable,
the full density in \eqref{eq:complexdensity} need not be smooth.
Finally $\Delta(-t)=\overline{\Delta(t)}$ is automatic. Values at opposite
frequency vectors are not additional free targets, and control on finitely
many diagonal vectors is not control of the entire law of the sum.

\section{A global three-sign calibration}
\label{sec:three}
The preceding families deliberately remain pure. We now fix three fair
sign marginals but permit pairwise dependence. The finite model allows
complete positivity constraints and an exact comparison between assigned
moments and the full Fourier supremum. It also shows why strict positivity
alone does not guarantee quadratic contact in a frequency optimization.
Write $r_{ij}=\E X_iX_j$ and $\tau=\E X_1X_2X_3$.

\begin{proposition}[Complete compatibility and the unequal dominant regime]
\label{prop:dominant}
Every law of three fair signs with the specified moments is uniquely
\begin{equation}\label{eq:threelaw}
 p(x)=\frac18\left(1+r_{12}x_1x_2+r_{13}x_1x_3+r_{23}x_2x_3
                              +\tau x_1x_2x_3\right).
\end{equation}
It exists if and only if
\begin{equation}\label{eq:threepositivity}
 1+r_{12}s_{12}+r_{13}s_{13}+r_{23}s_{23}\ge|\tau|
 \quad\text{for all }s_{ij}\in\{-1,1\},\quad s_{12}s_{13}s_{23}=1.
\end{equation}
For any such law put $R_2=r_{12}^2+r_{13}^2+r_{23}^2$. Then
\begin{equation}\label{eq:dominant}
 \Dt(P)=|\tau|\quad\Longleftrightarrow\quad \tau^2\ge R_2.
\end{equation}
In the dominant regime the frequencies $t_i=\pi/2$ attain the supremum.
\end{proposition}
\begin{proof}
The eight products $\prod_{i\in A}x_i$, $A\subseteq\{1,2,3\}$, form the
Fourier--Walsh basis on the cube. Normalization, zero singleton means,
three pair coefficients and $\tau$ determine every coefficient, giving
\eqref{eq:threelaw}. Each admissible pair-sign pattern has two opposite
preimages with opposite triple products. Their masses are nonnegative
exactly under \eqref{eq:threepositivity}.
Writing $s_i=\sin t_i$, $c_i=\cos t_i$, the Fourier defect is
\begin{equation}\label{eq:threefourier}
 \Delta=-r_{12}s_1s_2c_3-r_{13}s_1s_3c_2-r_{23}s_2s_3c_1
                              -\ii\tau s_1s_2s_3.
\end{equation}
Where all $s_i\ne0$, put $y_i=\cot t_i$ and
$a=(r_{23},r_{13},r_{12})$. Then
\begin{equation}\label{eq:cotprofile}
 |\Delta|^2=\frac{(a\cdot y)^2+\tau^2}{\prod_i(1+y_i^2)}.
\end{equation}
If $R_2\le\tau^2$, Cauchy--Schwarz and
$\prod_i(1+y_i^2)\ge1+\sum_i y_i^2$ bound this by $\tau^2$.
Continuity extends the bound to zero sines, and $y=0$ attains it.
If $R_2>\tau^2$, set $y=\varepsilon a$. Expansion at zero gives
\[
 |\Delta|^2=\tau^2+
       \varepsilon^2R_2(R_2-\tau^2)+O(\varepsilon^4)>\tau^2
\]
for sufficiently small positive $\varepsilon$. This proves both directions.
\end{proof}

\begin{theorem}[Unequal three-sign boundary regime]\label{thm:unequal-boundary}
For an admissible fair three-sign law with $a_1=|r_{23}|$,
$a_2=|r_{13}|$, $a_3=|r_{12}|$, let
$q=\max_i a_i$ and $R_2=\sum_i a_i^2$.  Then
\[
 \boxed{\Dt(P)=q\quad\Longleftrightarrow\quad
 2q^2\ge R_2+\tau^2.}
\]
(If $\tau^2\ge R_2$, both sides reduce to $a_2=a_3=0$, $|\tau|=q$, as in
Proposition~\ref{prop:dominant}.)  If the condition holds, choosing the frequency of a maximal pair term
at its pure-pair configuration attains the supremum.  This theorem does
not determine the remaining unequal interior regime
$2q^2<R_2+\tau^2$.
\end{theorem}
\paragraph{Why a single pair can dominate globally.}
The pure-pair frequency always realizes the largest pair coefficient
$q$. The obstacle is constructive interference between the other two
pair terms and the triple interaction.  Optimizing the complex defect
in one cotangent variable reduces this to a two-by-two positive
semidefinite matrix.  Its determinant is nonnegative precisely on the
dominant side of the displayed threshold; a perturbation of the
pure-pair frequency proves necessity.  After a global bit flip the
defect is the overlap of real product vectors with
$a_1|100\rangle+a_2|010\rangle+a_3|001\rangle+\ii\tau|000\rangle$.
This is analogous to, but distinct from, the four-amplitude states
$a|100\rangle+b|010\rangle+c|001\rangle+d|111\rangle$ of~\cite{Tamaryan2008},
whose largest-coefficient regime is $l^2\ge b^2+c^2+d^2+2bcd/l$; here the
triple term is in quadrature, the product vectors are real, and no
cross term appears.
\begin{proof}
Write the cotangent profile~\eqref{eq:cotprofile} with
$a=(a_1,a_2,a_3)$ after choosing signs of the $y_i$ to align with the
pair coefficients; this cannot decrease the absolute real part.
By relabelling suppose $q=a_1$.  Put
$U=(1+y_2^2)(1+y_3^2)\ge1$ and $B=a_2y_2+a_3y_3$.
At fixed $y_2,y_3$ the assertion $|\Delta|^2\le q^2$ is equivalent
to positivity of the symmetric matrix
\[
 M=\begin{pmatrix}
   q^2(U-1)&-qB\\
   -qB&q^2U-B^2-\tau^2
 \end{pmatrix}.
\]
If $q^2\ge a_2^2+a_3^2+\tau^2$, Cauchy--Schwarz yields
$B^2\le(a_2^2+a_3^2)(U-1)$.  Both diagonal entries of $M$ are then
nonnegative. Its determinant satisfies
\[
 \det M/q^2
 =U[q^2(U-1)-B^2]-\tau^2(U-1)
 \ge\tau^2(U-1)^2\ge0.
\]
Hence $M$ is positive semidefinite; continuity includes all zero-sine
frequencies.  A pure-pair frequency realizes $q$.

Conversely, if $|\tau|>q$, the triple-frequency witness already gives
$\Dt(P)\ge|\tau|>q$.  If $q^2>\tau^2$ and
$b^2:=a_2^2+a_3^2>q^2-\tau^2$, put
$y_2=\varepsilon a_2$, $y_3=\varepsilon a_3$ and
$y_1=1/(\varepsilon k)$ for fixed $k>0$.
Expansion of the exact profile gives
\[
 |\Delta|^2=q^2+\varepsilon^2
 [2qkb^2+(\tau^2-q^2)k^2-q^2b^2]+O(\varepsilon^4).
\]
With $k=qb^2/(q^2-\tau^2)$ the bracket is
$q^2b^2(b^2/(q^2-\tau^2)-1)>0$.
If $q^2=\tau^2$ and $b>0$, the bracket is positive for any
$k>q/2$.  Thus failure of the threshold creates frequencies with
$|\Delta|>q$ in every case.  (If $b=0$, failure of the threshold
reduces to $|\tau|>q$.)
\end{proof}

This general dominant criterion does not supply the remaining profile
when $\tau^2<R_2$ and the three correlations differ. Equal correlations,
however, permit a complete reduction. Symmetry alone will not be used to
assert diagonal optimality; the proof excludes every competing interior
stationary configuration and every boundary.

\begin{theorem}[The full equal-correlation profile]
\label{thm:threeprofile}
For $r_{12}=r_{13}=r_{23}=r$, admissibility is exactly
\begin{equation}\label{eq:equalbody}
 -\frac13\le r\le1,\qquad
 |\tau|\le b(r):=\min(1+3r,1-r).
\end{equation}
For every admissible $(r,\tau)$,
\begin{equation}\label{eq:D3}
 D_3(r,\tau)=
 \begin{cases}
 |\tau|,&\tau^2\ge3r^2,\\[1mm]
 \displaystyle\frac{6\sqrt3\,|r|^3}{9r^2-\tau^2},&\tau^2<3r^2.
 \end{cases}
\end{equation}
In the second regime the maximum is attained at equal first-quadrant
frequencies satisfying
\begin{equation}\label{eq:maxfrequency}
 \cos^2t_i=\frac{3r^2-\tau^2}{9r^2-\tau^2}.
\end{equation}
For fixed $r$, the attainable values of the full defect form exactly
$[D_3(r,0),D_3(r,b(r))]$.
\end{theorem}
\begin{proof}
The pair-sign sum in \eqref{eq:threepositivity} is $3$ or $-1$, giving
\eqref{eq:equalbody}. The dominant regime is
Proposition~\ref{prop:dominant}, including $r=0$.
Suppose $\tau^2<3r^2$, so $r\ne0$. Replacing each sine and cosine by its
absolute value can only increase the squared real part in
\eqref{eq:threefourier}, and preserves the squared imaginary part.
Those nonnegative values are simultaneously attained in the first
quadrant. If a sine vanishes, the modulus is at most $|r|$.
The equal choice $\cos^2t_i=1/3$ already gives at least
$2|r|/\sqrt3>|r|$, so such a boundary cannot maximize.
With $y_i=\cot t_i\ge0$ and $S=y_1+y_2+y_3$, it remains to maximize
\begin{equation}\label{eq:equalcot}
 \frac{r^2S^2+\tau^2}{\prod_i(1+y_i^2)}.
\end{equation}
If $y_i=0$ but $S>0$, its one-sided derivative in $y_i$ is strictly
positive. The all-zero point is not maximal in this regime by
Proposition~\ref{prop:dominant}. Thus a maximum is an interior
stationary point. Its equations are
\[
 \frac{y_i}{1+y_i^2}=\frac{r^2S}{r^2S^2+\tau^2}=:h>0.
\]
Two distinct positive solutions on the left are reciprocal, say
$z$ and $1/z$. If both occur among three coordinates, then
$S>z+1/z$, whereas
$h\le1/S<1/(z+1/z)=z/(1+z^2)=h$, a contradiction.
All $y_i$ are therefore equal.
Put $c=\cos^2t$. The squared objective becomes
\[
 (1-c)^2\{\tau^2+(9r^2-\tau^2)c\},\qquad 0\le c\le1,
\]
and its derivative is
\[
 3(1-c)\{3r^2-\tau^2-(9r^2-\tau^2)c\}.
\]
The unique interior maximum gives \eqref{eq:maxfrequency}, and substitution
gives \eqref{eq:D3}. The expression is continuous and nondecreasing in
$|\tau|$; together with \eqref{eq:equalbody} this proves the final interval.
\end{proof}

The moments specify a law, while $D_3(r,\tau)=D_3(r,-\tau)$ does not
remember its sign of triple interaction. At $r=0$ the model is pure and
$D_3=|\tau|$. At $r\ne0$ it is not pure: the third Lancaster and Streitberg
measures see only $\tau$, while \eqref{eq:threefourier} also contains pair
correlations. Their common third-order identity follows from the
partition definitions discussed in \cite{P15}; it must not be substituted
for the full defect in \eqref{eq:D3}. In particular $r=1,\tau=0$ gives
$2/\sqrt3$, outside the restricted pure ceiling.

\begin{corollary}[Quadratic, quartic and flat frequency contact]
\label{cor:contactorder}
In Proposition~\ref{prop:dominant}, if $\tau^2>R_2$, the squared frequency
deficit at $y=0$ has positive definite quadratic part
\[
 \tau^2\|y\|^2-(a\cdot y)^2.
\]
If $\tau^2=R_2>0$, then along $y=\varepsilon a$ the exact squared deficit is
\begin{equation}\label{eq:quarticexact}
 R_2-|\Delta|^2=
 \frac{R_2\varepsilon^4(E_2+\varepsilon^2E_3)}
      {\prod_{i=1}^3(1+\varepsilon^2a_i^2)},\qquad
 E_2=\sum_{i<j}a_i^2a_j^2,\quad E_3=\prod_i a_i^2.
\end{equation}
It is quartic with positive leading coefficient when at least two pair
correlations are nonzero. If only one is nonzero, the indicated line is
flat and consists of maximizers. With at least two nonzero correlations,
$y=0$ is an isolated maximizing point in this local frequency chart.
For $r=1/4$, $\tau=\sqrt3/4$, all eight masses are strictly positive and,
at $t_i=\pi/2-u$,
\begin{equation}\label{eq:equalquartic}
 D_3-|\Delta(t)|=
 \frac{3\sqrt3}{2}|r|u^4+O(u^6).
\end{equation}
Consequently strict positivity alone does not imply a positive quadratic
lower bound for the frequency deficit.
\end{corollary}
\begin{proof}
Expand \eqref{eq:cotprofile} at zero to obtain the quadratic form;
its least eigenvalue is $\tau^2-R_2>0$ in the strict regime.
At equality, the numerator along $\varepsilon a$ is
$R_2+\varepsilon^2R_2^2$. Expanding the denominator exactly gives
\eqref{eq:quarticexact}. Here $E_2>0$ exactly when at least two $a_i$ are
nonzero. Equality in both inequalities used in
Proposition~\ref{prop:dominant} requires $y$ parallel to $a$ and at most
one nonzero component of $y$. With two nonzero components of $a$ this
forces $y=0$. Frequencies with a zero sine have value at most
$\max_i|a_i|<\sqrt{R_2}$, so there is no missing boundary maximizer.
With one nonzero $a_i$, \eqref{eq:cotprofile} is constant along its axis.
For the stated equal-correlation law the smallest mass is
$(3-\sqrt3)/32>0$. Put $c=\sin^2u$ in the one-variable profile to get
$|\Delta|^2=3r^2(1-3c^2+2c^3)$, whose square-root expansion yields
\eqref{eq:equalquartic}. The distance of this frequency vector from the
local maximizer is of order $|u|$, proving the final obstruction.
\end{proof}

For comparison, the unequal zero-triple slice is classical. Write
$a=|r_{12}|$, $b=|r_{13}|$, $c=|r_{23}|$. At $\tau=0$, signs of the cotangents
can align the three numerator terms, so the maximum is that of a
nonnegative three-term W tensor. Allowing complex local phases cannot
increase it: replacing local entries by their moduli aligns all terms
and preserves their norms. The formula of
\cite[Section~III, equations~(31) and~(33)]{Tamaryan}, after removal of
its unit normalization, therefore gives
\begin{equation}\label{eq:Wknown}
 D_3=
 \begin{cases}
 \max(a,b,c),&2\max(a^2,b^2,c^2)\ge a^2+b^2+c^2,\\
 \displaystyle\frac{abc}{2\mathcal A_\triangle},&
             2\max(a^2,b^2,c^2)<a^2+b^2+c^2,
 \end{cases}
\end{equation}
where $\mathcal A_\triangle$ is the area of the acute triangle with sides
$a,b,c$. The all-zero case has value zero. This is a cited specialization,
not an additional new general theorem. For $\tau\ne0$, unrestricted
complex product-state optimization, such as that considered in
\cite{TamaryanPhase}, is a different problem; we have not identified it
with our real frequency circles. No complete unequal-correlation formula
below the dominant threshold is claimed here.

\section{Scope, open problems and interpretation}
\label{sec:scope}
The common centered-tensor mechanism reduces simultaneous constraints to
one-dimensional factors. On a lattice their rational contact ideal is
fixed before interpolation; for continuous marginals it is replaced by a
polynomial differential multiplier. Both produce explicit affine maps
from targets to signed perturbations, and positivity then specifies a
neighborhood of realizable targets. The norm ball is only an inner bound,
whereas \eqref{eq:latticebody} is exact for the selected family.

The parity construction makes a different point: the largest possible
pure defect can coexist with an arbitrarily long finite moment mask and
algebraic Fourier zeros. This changes the marginal when the mask depth
is changed. The one-dimensional minimum radius does not classify all
multivariate couplings or determine their smallest total support.
The positive three-sign calibration, in turn, shows that even a complete
finite compatibility body can have a degenerate frequency maximum.
It concerns a fixed law and a frequency deficit, not distance of laws to
universal extremizers or the fixed-marginal profile gap.

The full attainable target image over all couplings is not computed here.
On a prescribed finite grid it is a linear image of a probability polytope;
its formal linear-programming description is different from an explicit,
economical boundary formula. Likewise, \eqref{eq:complexbudget} is a
sufficient radius for specified channels, not an optimal radius over
all constructions. These are scope limitations, not new impossibility
claims or asserted open problems about linear programming.

\paragraph{A remaining analytic problem.}\label{open:unequal}
For admissible three-sign laws \eqref{eq:threelaw} with $\tau\ne0$,
$\tau^2<r_{12}^2+r_{13}^2+r_{23}^2$, unequal absolute pair correlations
and $2q^2<R_2+\tau^2$ (the complementary case is Theorem~\ref{thm:unequal-boundary}),
determine a full analytic profile of $\Dt$ and its maximizing frequency
sets, including transitions to boundary maximizers. The equal-correlation,
dominant and zero-triple results above do not solve that remaining region.
An unrestricted complex tensor norm cannot be substituted without proving
that it has the same real-circle maximizers.

No statistical guarantee, rational-irreducibility test, or arbitrary
control of the whole sum distribution follows from the constructions.
Such conclusions require additional data and arguments.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}